%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[british]{babel}
\usepackage[textwidth=158mm,top=25mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{RGB}{21,61,87}
\usepackage[unicode,colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdftitle={The greatest exception and the exact count for seven binary cubes},
 pdfauthor={Baris Ari},pdfsubject={Additive number theory and formal verification}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} The greatest exception and the exact count\\[4pt]
for seven binary cubes\par}
\vspace{11pt}
{\large Baris Ari\par}
\smallskip
{\small Independent Researcher \(\cdot\) BarisLabs\par}
\end{center}
\begin{abstract}
A binary cube is a positive integer whose binary expansion consists of three
copies of the same block. Valentin Strach reported that exactly
\(30\,446\,294\) positive integers are not sums of at most seven binary
cubes and that the greatest is \(34\,376\,221\,854\).
We give a complete Lean verification of both statements.
For large block lengths, we prescribe three integer moments and adjust
the coefficients without changing those moments. For the finite count,
we group summands by length and count missing positions in short windows
of consecutive periods. Above \(2^{33}\) only thirteen residue classes
modulo \(4\,196\,353\) can contain exceptions. The proof verifies the required finite calculations
as well as the unbounded construction.
\end{abstract}

\section{Introduction}

Repeating the binary block \(10\) three times gives \(101010\), or \(42\).
The block \(1\) gives \(7\). Thus \(56=42+7+7\) uses three binary cubes,
with a repeated summand. Throughout, blocks begin with \(1\), repetitions
are allowed, and \(S_r\) denotes the set of sums of \emph{at most} \(r\)
binary cubes. In particular \(0\in S_r\) by the empty sum. Write
\[
 N=34\,376\,221\,854,\qquad
 \mathcal E=\{n\in\mathbb Z:n>0,\ n\notin S_7\}.
\]

\begin{theorem}[Strach's values {\cite[Theorem~1]{Strach}}]\label{thm:main}
The exceptional set satisfies
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item \(N\notin S_7\) and \(n\in S_7\) for every integer \(n>N\).
\item \(\#\mathcal E=30\,446\,294\).
\end{enumerate}
\end{theorem}

Why seven? Rajasekaran, Shallit and Smith~\cite[Conjecture~25]{RSS}
posed an exact question about nine summands. Kane, Sanna and
Shallit~\cite[Conjecture~16]{KSS} recorded it in their study of
Waring's problem for binary powers. The exact eventual order
\(b^{k-1}+k\) for \(k\) copies of a base-\(b\) block, on multiples
of \(\gcd(k,1+b+\cdots+b^{k-1})\), holds for \(b,k\ge2\).
For binary cubes the divisor is \(\gcd(3,7)=1\) and the order is seven
\cite[Theorem~1]{AriWaring}. Thus six leave infinitely many exceptions.
For eight terms there are \(26\,778\) exceptions, the last \(1\,076\,424\),
and for nine there are \(4\,921\), the last \(147\,615\)~\cite{Ari89}.
Seven is the smallest budget for which the counting question has a finite answer.

\subsection{Relation to Strach's work}

Both numerical conclusions are due to Valentin Strach~\cite{Strach,StrachCode}.
His Theorem~2 and the additional interval proof described in
\cite[\S4]{Strach} give Lean coverage for
\[
 n\ge 2\,355\,923\,787\,770,\qquad
 60\,137\,932\,797\le n\le 2\,233\,391\,384\,572,
\]
respectively. The declarations are \texttt{Fixed.seven\_binary\_cubes}
and \texttt{Seven.seven\_range}. His argument uses computation below
the second range and between the two ranges. In particular, the count
in his Theorem~3 is computational. His two calculations agree on
\(30\,426\,391\) exceptions below \(2^{33}\) and \(19\,903\) from
\(2^{33}\) through \(43\,717\,322\,213\).

The contribution here is a complete Lean certification of
Theorem~\ref{thm:main}, including both directions of the count.
Several ingredients are shared. In Strach's notation, the upper
construction at length \(M\ge16\) uses the three shorter lengths
\(M-1,M-3,M-5\) of his \(A(M)\)~\cite[Lemma~4]{Strach}.
In decreasing order of scale the first three entries of our direction
\((-448,620,-217,45)\) become \((-217,620,-448)\), the negative of
his vector in Table~1. Strach proves coverage by projecting boxes
onto a lattice quotient. Here we prescribe three integer moments and
round the coefficients, building on \cite[Lemma~4]{AriWaring}.

Strach's programs already use fixed-length coefficient intervals, doubling
by shifts, the division at \(2^{33}\) and tests on short sums by residue
\cite[\S3]{Strach}. See in particular \texttt{d3.cpp} and \texttt{cand.cpp}
in \texttt{count/claude} and \texttt{cubes.cpp} in \texttt{count/codex}
in~\cite{StrachCode}. To count exactly we determine when a short sum
with a given residue is large enough to complete a representation.
All numerical tests below are specified in terms of finite sets of
integers. No output of the earlier programs is assumed.

Section~\ref{sec:bits} gives the common arithmetic. Section~\ref{max:section}
proves the maximum, including all successive scales.
Sections~\ref{cnt:lower} and~\ref{cnt:upper} count on the two sides
of \(2^{33}\). Section~\ref{sec:lean} relates the argument to Lean.

\section{Coefficient intervals and exact finite arithmetic}\label{sec:bits}

Intervals used as sets consist of integers. Write \(X+Y\) for a sumset,
\(a+X\) for a translate and \(dX\) for the sum of \(d\) copies of a set,
with \(0X=\{0\}\). Write \(\rho_p(X)\) for the set of least non-negative
residues of \(X\) modulo \(p>0\). For \(T=2^m\), \(m\ge1\), put
\[
 P(T)=T^2+T+1,\qquad U(T)=T^3-1,\qquad
 \mathcal C(T)=\{aP(T):T/2\le a<T\}.
\]
The three terms of \(aP(T)\) place the binary digits of \(a\) in disjoint
positions, giving exactly the cubes of block length \(m\).
We call \(T\) their scale. The largest is \((T-1)P(T)=U(T)\).

\begin{lemma}\label{lem:blocks}
For \(d\ge1\), the elements of \(d\mathcal C(T)\) are exactly the multiples
\(aP(T)\) with \(dT/2\le a\le d(T-1)\). Allowing from one to \(d\) terms
gives every coefficient from \(T/2\) through \(d(T-1)\).
\end{lemma}
\begin{proof}
Start all \(d\) coefficients at \(T/2\). Distribute any excess of at most
\(d(T/2-1)\) among them, filling each in turn up to \(T-1\).
The upper end of the interval for \(j\) terms plus one is at least the
lower end for \(j+1\), since the difference is \((j-1)(T/2-1)\).
\end{proof}

Let \(B_{m,r}\) consist of sums of at most \(r\) cubes of block lengths
at most \(m\). For \(m=0\) or \(r=0\) this is \(\{0\}\).
The following recurrence is used both on ordinary integers and after
reducing each set and each sum modulo \(p\).
\begin{equation}\label{eq:round}
 B_{m,r+1}=B_{m,r}\ \cup\
 \bigcup_{j=1}^m\bigl(\mathcal C(2^j)+B_{m,r}\bigr).
\end{equation}
Indeed a nonempty sum can be split off at one summand, and every term
on the right is permitted. Each round uses a fixed copy of the previous
round. If \(n<2^m P(2^{m+1})\), the least cube at the next scale, then
\(n\in S_r\) is equivalent to \(n\in B_{m,r}\).

Encode a finite set \(X\) of non-negative integers by
\(\sum_{i\in X}2^i\), with bit zero the least significant bit.
Union is bitwise OR. Translation by \(a\ge0\) is a left shift by \(a\).
For a cyclic translation first retain the low \(p\) bits \(z\).
Put \(s=a\bmod p\). The result is the bitwise OR of
\((2^s z)\bmod 2^p\) and \(\lfloor z/2^{p-s}\rfloor\).
The latter places the overflowing positions at their wrapped indices,
so the rule also works for \(s=0\).

For clarity, the following procedure adds a block of length \(j\)
to a set \(X\). Write \(\tau_a\) for a shift or a cyclic translation,
according to the calculation. Put \(g=P(2^j)\) and set
\[
 Y_0=X,\qquad Y_{i+1}=Y_i\cup\tau_{2^i g}(Y_i)
 \quad(0\le i<j-1),\qquad
 \text{output }\tau_{2^{j-1}g}(Y_{j-1}).
\]
Induction shows that \(Y_i\) adds exactly the coefficients
\(0,\ldots,2^i-1\) times \(g\). The final shift adds the leading bit.
This proves the procedure in both settings. A full interval \([a,a+l)\)
is tested by shifting right by \(a\) and comparing the low \(l\) bits
with \(2^l-1\). These rules and the parameters in the tables suffice
to repeat the finite computations with arbitrary-precision integers.

\input{maximum}

\input{count}

\input{verification}

\end{document}

%% file: maximum.tex
\section{The greatest exception}\label{max:section}

At the proposed last exception \(N=34\,376\,221\,854\), a term of
length \(12\) leaves very little room for the other six terms. If
we omit that length, size alone forces at least four terms of length
\(11\). The two possibilities lead to different finite tests. Just
above \(N\) they become complementary constructions, and further up
we can work with a single choice of the longest block length at a time.

\subsection{Two obstructions at the endpoint}

Write
\[
 \begin{aligned}
 p&=P(4096)=16\,781\,313, & q&=P(2048)=4\,196\,353,\\
 F&=2048p=34\,368\,129\,024, & b&=N+1-F=8\,092\,831.
 \end{aligned}
\]
\begin{lemma}\label{max:failure}
We have \(N\notin S_7\).
\end{lemma}
\begin{proof}
Two applications of the method of Section~\ref{sec:bits} give
\[
 8\,092\,830\notin B_{7,6},\qquad
 3\,894\,431\notin \rho_q(B_{10,3}) .
\]
For reproducibility, in the first test use six ordinary rounds on
lengths \(1,\ldots,7\), and in the second use three cyclic rounds
on lengths \(1,\ldots,10\) with period \(q\). The resulting sets have
respectively \(5\,637\,418\) and \(4\,196\,340\) elements. The bit at
the displayed index in each is zero.

The least cube of length \(13\) exceeds \(N\), and \(F+p>N\).
Thus a term of length at least \(12\) must equal \(F\). It leaves
\(N-F=b-1<128P(256)\), so the remaining terms all have length at
most \(7\). This contradicts the first test.

Otherwise the sum with at most three terms of length \(11\) is at most
\[
 3U(2048)+4U(1024)=30\,064\,771\,065<N.
\]
Removing all terms of length \(11\) therefore leaves at most three
terms of length at most \(10\). Their sum is congruent to \(N\)
modulo \(q\), contradicting the second test.
\end{proof}

\subsection{From residues to intervals}

For each power of two \(T\ge4096\), consider the band
\[
 I(T)=\left[\frac{65T^3}{128},\frac{65T^3}{16}\right).
\]
Split it at \(7T^3/8\), with equality in the upper part. Write
\(\mathrm L(T)\) and \(\mathrm H(T)\) for the following assertions.
For every residue modulo \(P(T)\) there is a representative \(s\)
satisfying the corresponding conditions
\[
 \begin{array}{lll}
 \mathrm L(T) & s\in S_6, & 0\le s\le T^3/256,\\
 \mathrm H(T) & s\in S_3, & T^3/16+4\le s\le T^3/4.
 \end{array}
\]
The lower part of the band leaves room for one term at scale \(T\).
In the upper part we reserve four places at this scale. The lower bound \(T^3/16+4\) on the short
sum is chosen so that the construction works even at the right endpoint.

\begin{lemma}\label{max:bands}
The lower part of \(I(T)\) lies in \(S_7\) if \(\mathrm L(T)\) holds,
and the upper part lies in \(S_7\) if \(\mathrm H(T)\) holds.
\end{lemma}
\begin{proof}
Given \(n\) in the part in question, choose \(s\equiv n\pmod{P(T)}\)
as above. In the lower part,
\[
 \frac T2 P(T)\le\frac{129}{256}T^3\le n-s
       <\frac78T^3\le U(T).
\]
In the upper part,
\[
 \frac T2 P(T)\le \frac58T^3\le n-s
       \le \frac{65}{16}T^3-\left(\frac{T^3}{16}+4\right)
       =4U(T).
\]
Here \(TP(T)/2=(T^3+T^2+T)/2\), and \(T\ge4096\) suffices for
both lower estimates. The integer \((n-s)/P(T)\) thus gives one
term in the first case and between one and four terms in the second
by Lemma~\ref{lem:blocks}.
\end{proof}

Since the right endpoint of \(I(T)\) is the left endpoint of \(I(2T)\),
we need only reach the upper part of \(I(4096)\), prove
\(\mathrm H(4096)\), and establish both assertions for every subsequent
scale.

\subsection{The transition at length twelve}

\begin{lemma}\label{max:seam}
Every integer in \([N+1,60\,129\,542\,144)\) belongs to \(S_7\),
and \(\mathrm H(4096)\) holds.
\end{lemma}
\begin{proof}
To supplement a single term of length \(12\), use offsets from the set
\[
 E=\mathcal C(256)+\bigl(B_{7,5}\ \cup\
                (128P(256)+B_{7,4})\bigr)\subseteq S_6.
\]
The alternative construction uses four terms of length \(11\).
For this we need short sums from
\[
 J=\bigl(\mathcal C(512)\cup\mathcal C(1024)\bigr)+B_{10,2}.
\]
Put \(h=9\,621\,054\) and \(\ell=h-b=1\,528\,223\).
The three finite calculations here are
\begin{align}
 [h,h+p)&\subseteq E,\label{max:full}\\
 [0,\ell)\setminus\rho_q(J-(N+1))
   &=\{436592,698222,1313284,1486193\},\label{max:gaps}\\
 \rho_p(\mathcal C(2048)+B_{10,2})&=[0,p).\label{max:first}
\end{align}
The last offset \(h+p-1=26\,402\,366\) in \eqref{max:full} equals
the six-term threshold reported in Strach's
\texttt{count/outputs/cand.txt}~\cite{StrachCode}. We verify this
period using just the displayed subset \(E\).
To reproduce \eqref{max:full}, form the union in parentheses by a
shift of \(8\,421\,504\) and a bitwise OR, then add the length-\(8\)
block by doubling as in Section~\ref{sec:bits}. Shift right by \(h\)
and retain the lowest \(p\) bits. The result is \(2^p-1\).
For \eqref{max:gaps}, compute \(B_{10,2}\) cyclically modulo \(q\),
add lengths \(9\) and \(10\) separately to this same vector, and
take the union. Rotate back by \(3\,894\,432=(N+1)\bmod q\).
Among the lowest \(\ell\) bits the zero positions are those displayed.
For \eqref{max:first}, use period \(p\) for the two rounds and the
final addition of length \(11\). The lowest \(p\) bits again give
\(2^p-1\).

First let \(n=N+1+i\) with \(0\le i<\ell\). Except at the four
indices in \eqref{max:gaps}, we have \(n\equiv x\pmod q\) for some
\(x\in J\). Since
\[
 2^{26}\le256P(512)\le x\le3U(1024),\qquad N+1\le n<F+h,
\]
we obtain
\[
 4096\le \frac{n-x}{q}\le8188.
\]
These are the permissible extremes for four terms at scale \(2048\).
At each of the remaining indices the following table expresses \(b+i\)
as a sum of six terms. The entry under \(t\) is the total coefficient
of \(P(t)\), with zero denoting omission.
\[
\begin{array}{r@{\qquad}rrrrrrr}
\toprule
 i\ \backslash\ t&256&128&64&32&16&8&4\\
\midrule
436592 &128&0&0&99&12&0&0\\
698222 &128&0&88&0&12&0&5\\
1313284&131&0&189&0&0&11&0\\
1486193&128&67&0&44&17&0&0\\
\bottomrule
\end{array}
\]
Indeed, the non-zero entries require respectively \((1,4,1)\),
\((1,2,1,2)\), \((1,3,2)\) and \((1,1,2,2)\) terms by
Lemma~\ref{lem:blocks}. Adding \(F\) gives \(n\).

Next let \(F+h\le n<7\cdot4096^3/8=60\,129\,542\,144\).
Write \(n-F-h=ap+r\) with \(0\le r<p\). Then \(0\le a\le1534\),
and \eqref{max:full} gives
\[
 n=(2048+a)p+(h+r)\in \mathcal C(4096)+E.
\]
Finally \eqref{max:first} gives representatives \(s\in S_3\) with
\[
 4096^3/16+4\le1024q\le s
 \le U(2048)+2U(1024)\le4096^3/4.
\]
This proves \(\mathrm H(4096)\).
\end{proof}

\subsection{Six finite lattice calculations}

For a tuple of scales \((t_i)\), let \(v\) be the row with entries
\(P(t_i)\). We want a column \(a\) of admissible coefficients with
\(va\equiv n\pmod{P(T)}\). The idea is to start at the centre of the
coefficient ranges, make a possibly very large displacement to obtain
the right residue, then use vectors of residue zero to return close
to the centre. Write \(\langle x\rangle=\lfloor x+1/2\rfloor\) for
rounding to a nearest integer.

\begin{lemma}\label{max:finite}
Both \(\mathrm H(T)\) and \(\mathrm L(T)\) hold for
\(T=8192,16384,32768\).
\end{lemma}
\begin{proof}
Write \(H_m,L_m\) for the two cases at \(T=2^m\), and \(M=P(T)\).
The table gives the scales, an integral centre \(c\) and the bounds
\(e\) on \(|a-c|\) that we shall prove, coordinate by coordinate.
We write column vectors as tuples and indicate rows explicitly.
\begingroup\small
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{clll}
\toprule
 & (t_i)&c&e\\
\midrule
H_{13}&(4096,2048,512)&(3072,1536,384)&(1010,502,122)\\
H_{14}&(8192,4096,512)&(6144,3072,384)&(1851,775,101)\\
H_{15}&(16384,8192,1024)&(12288,6144,768)&(3069,1540,91)\\
L_{13}&(1024,512,256,64)&(768,895,192,48)&(174,383,49,10)\\
L_{14}&(2048,1024,512,128)&(1536,1791,384,96)&(232,731,56,18)\\
L_{15}&(4096,2048,1024,512)&(3072,3583,768,384)&(376,647,105,44)\\
\bottomrule
\end{array}
\]
\endgroup
In each row \([c_i-e_i,c_i+e_i]\) lies in
\([t_i/2,t_i-1]\), except that the second coordinate in the lower
cases is allowed the interval \([t_2/2,3(t_2-1)]\).
By Lemma~\ref{lem:blocks} this costs at most three terms there,
giving at most six in total. In the upper cases the first term, of
scale \(T/2\), contributes at least \(T^3/16+4\). The sum is less
than \((1/8+1/64+1/4096)T^3<T^3/4\).
In the lower cases it is less than
\[
 (1/8^3+3/16^3+1/32^3+1/64^3)T^3<T^3/256.
\]

Lattice reduction gave the following integer matrices \(G\). We
verify directly that their columns have weighted value divisible
by \(M\) and that the rounding errors are small enough.
\begingroup\small
\[
\setlength{\arraycolsep}{3pt}
\begin{array}{c@{\qquad}c@{\qquad}c}
 H_{13}&H_{14}&H_{15}\\[2pt]
 \begin{pmatrix}
 45&-1728&526\\-70&-255&-832\\32&-1&-127
 \end{pmatrix}&
 \begin{pmatrix}
 1310&-217&-2176\\551&310&689\\37&-128&-38
 \end{pmatrix}&
 \begin{pmatrix}
 217&2558&-3363\\-310&1191&1580\\128&37&17
 \end{pmatrix}\\[10pt]
 L_{13}&L_{14}&L_{15}\\[2pt]
 \begin{pmatrix}
 56&21&-33&-238\\-216&-87&397&-67\\
 -31&13&-38&-16\\-1&-11&-5&-3
 \end{pmatrix}&
 \begin{pmatrix}
 -128&16&165&-156\\256&176&626&-405\\
 0&63&-28&21\\-1&2&10&24
 \end{pmatrix}&
 \begin{pmatrix}
 -1&92&-514&-146\\7&904&12&371\\
 -14&29&-13&-154\\8&4&-5&-72
 \end{pmatrix}
\end{array}
\]
\endgroup
The next data specify a displacement \(d\) of weighted residue one
and the exact rational combination \(f/M\) of columns cancelling it.
The checks by multiplication are
\begin{equation}\label{max:cert}
 vd=1+M\lambda,\qquad vG=M\mu,\qquad Gf=-Md,
\end{equation}
where \(\mu\) is a row. The three moduli in increasing order are
\(67\,117\,057,\ 268\,451\,841,\ 1\,073\,774\,593\).
\begingroup\small
\[
\begin{array}{clrl}
\toprule
 &d&\lambda&\mu\\
\midrule
H_{13}&(-593,-59,-11)&-152&(7,-448,79)\\
H_{14}&(507,83,55)&132&(362,-35,-501)\\
H_{15}&(-927,-291,-55)&-250&(35,714,-742)\\
L_{13}&(72,-40,31,3)&1&(0,0,1,-4)\\
L_{14}&(40,-161,5,-11)&0&(-1,1,5,-4)\\
L_{15}&(-153,-423,40,21)&-4&(0,5,-8,-1)\\
\bottomrule
\end{array}
\]
\endgroup
\begingroup\small
\[
\begin{array}{cl}
\toprule
 &f\\
\midrule
H_{13}&(23022077,-22383255,163796)\\
H_{14}&(-90051875,89494857,-589732)\\
H_{15}&(358296217,357182143,-1179556)\\
L_{13}&(25291967,-1176210,24114734,22807948)\\
L_{14}&(92274861,-10209396,92014236,89396731)\\
L_{15}&(90637529,355478795,-360719787,368053900)\\
\bottomrule
\end{array}
\]
\endgroup

Put \(z=n-vc\), \(r=zf/M\), and for an integer column \(k\) form
\[
 a=c+zd+Gk.
\]
By \eqref{max:cert} we have \(va\equiv n\pmod M\) and
\(a-c=G(k-r)\). Except in \(H_{13}\), choose
\(k_i=\langle r_i\rangle\). The bound in the first table is then
\(e_i=\lfloor\sum_j|G_{ij}|/2\rfloor\), since \(a-c\) is integral.

For \(H_{13}\) round backwards, correcting each target for the
errors already made. Put \(\epsilon_i=k_i-r_i\), and choose
\[
 k_3=\langle r_3\rangle,\qquad
 k_2=\langle r_2+\epsilon_3/8\rangle,\qquad
 k_1=\left\langle r_1-\frac{40\epsilon_2+123\epsilon_3}{64}\right\rangle.
\]
If \(\delta_i\) is the chosen integer minus its corrected target,
then \(|\delta_i|\le1/2\) and
\[
 a-c=G
 \begin{pmatrix}1&-5/8&-2\\0&1&1/8\\0&0&1\end{pmatrix}\delta
 =\frac18
 \begin{pmatrix}
 360&-14049&1760\\-560&-1690&-5791\\256&-168&-1529
 \end{pmatrix}\delta.
\]
Consequently the absolute errors are bounded by
\((16169,8041,1953)/16\), giving the first row after taking floors.
\end{proof}

\subsection{Uniform constructions from scale 65,536}

Since \(P(iD)=1+iD+i^2D^2\), a linear combination of the
\(P(iD)\) involves only three moments of its coefficients. We shall prescribe those moments, then vary the
coefficients without changing them. One extra coefficient at scale
\(T\) can take any integral value, since it has no effect modulo
\(P(T)\).

\begin{lemma}\label{max:large}
For every power of two \(T\ge65536\), both \(\mathrm H(T)\) and
\(\mathrm L(T)\) hold.
\end{lemma}
\begin{proof}
Write \(T=tD\). The following table specifies the indices \(i\) of the
scales \(iD\), the numbers of terms at these scales, and the centres
\(c_i\) of their coefficient ranges. We adjoin \(t\) to the list
of indices with \(c_t=0\).
\[
\begin{array}{c@{\quad}r@{\quad}ccc@{\quad}rr}
\toprule
 &t&(i)&\text{numbers of terms}&(c_i/D)&d&L\\
\midrule
 \mathrm H&32&(1,4,16)&(1,1,1)&(3/4,3,12)&4&48\\
 \mathrm L&64&(1,2,4,8)&(1,1,2,1)&(3/4,3/2,6,6)&2&72\\
\bottomrule
\end{array}
\]
In particular \(4\mid D\), with \(D\ge2048\) in the upper case
and \(D\ge1024\) in the lower. Let \(n\) be the target. Take the
least non-negative residue of \(n-\sum_i c_iP(iD)\) modulo \(P(T)\)
and write it as \(A+DR\) by nearest division by \(D\). Then
\[
 |A|\le D/2,\qquad |R|\le4097D,
\]
since the residue is at most \(4096D^2+64D\).
For integral corrections \(x_i\) at all indices, including \(t\),
we want
\[
 \sum_i x_i=A,\qquad \sum_i ix_i=B,\qquad
 \sum_i i^2x_i=C,\qquad B+DC=R.
\]
Indeed these equations give \(\sum_i x_iP(iD)=A+DR\).

\paragraph{Choosing the moments.}
The polynomial \(X^2-LX+512\) has as its roots the last two
indices in each augmented list. Thus
\(W=512A-LB+C\) controls a combination of the earlier coordinates
alone. To make \(W\) small while ensuring integrality below, put
\[
 C=4A-3R-3dj,\qquad B=R-DC.
\]
Then \(C\equiv A\pmod3\) and \(C\equiv B\pmod d\), since
\(d\mid4\) and \(d\mid D\). As
\(W=512A-LR+(LD+1)C\), incrementing \(j\) decreases \(W\)
by \(3d(LD+1)\). Choosing \(j\) by nearest division gives
\[
 |W|\le \frac{3d}{2}(LD+1),\qquad
 |C|\le\frac{3d}{2}+\frac{256D+4097LD}{LD+1}\le4200.
\]
Let \(v=(C-A)/3\), \(w=(C-B)/d\).

\paragraph{Upper part.}
In the order \(1,4,16,32\) take the corrections
\begin{align*}
 (x,y,z,u)={}&(A-61v-48w,\ 84v+67w,\ -29v-24w,\ 6v+5w)\\
             &{}+k(-448,620,-217,45).
\end{align*}
Direct substitution gives the prescribed three moments for all
integers \(k\). Each unit increase of \(k\) decreases \(E=10x-y\)
by \(5100\), so we can arrange \(|E|\le2550\). We have
\[
 W=465x+336y,\qquad 1024A-C=1023x+1008y+768z.
\]
Since \(|W|\le288D+6\) and \(D\ge2048\), it follows that
\begin{align*}
 |x|&=\frac{|W+336E|}{3825}
 \le\frac{288D+6+336\cdot2550}{3825}<D/4,\\
 |y|&=\frac{|10W-465E|}{3825}
 \le\frac{10(288D+6)+465\cdot2550}{3825}<D,\\
 768|z|&\le512D+4200+1023D/4+1008D<768\cdot4D .
\end{align*}
Thus \(3D/4+x,\ 3D+y,\ 12D+z\) give one term each at
\(D,4D,16D\). Dropping \(u\) leaves the desired residue.
The term of scale \(16D=T/2\) alone contributes at least
\(T^3/16+4\), and the sum is less than
\((1+4^3+16^3)D^3<T^3/4\).

\paragraph{Lower part.}
In the order \(1,2,4,8,64\) take
\begin{align*}
 (x,y,z,u,s)={}&(A-5v+4w,\ 6v-5w,\ -v+w,\ 0,\ 0)\\
 &{}+j'(8,-14,7,-1,0)+k(-160,0,294,-135,1).
\end{align*}
Again the moments are \(A,B,C\), independently of \(j',k\).
Choose \(j'\) by nearest division to give \(|y|\le7\), then
\(k\) to give \(|x|\le80\) without changing \(y\). Now
\[
 \begin{aligned}
 W&=441x+372y+240z,\\
 4096A-C&=4095x+4092y+4080z+4032u.
 \end{aligned}
\]
Using \(|W|\le216D+3\) and \(D\ge1024\), we find
\begin{align*}
 240|z| &\le216D+3+441\cdot80+372\cdot7<240\cdot5D/4,\\
 4032|u|&\le2048D+4200+4095\cdot80+4092\cdot7+4080\cdot5D/4\\
 &<4032\cdot2D .
\end{align*}
Hence \(3D/4+x,\ 3D/2+y,\ 6D+u\) each give one term at
\(D,2D,8D\), respectively. At scale \(4D\) we have
\(4D\le6D+z\le8D-2\), giving two terms by Lemma~\ref{lem:blocks}.
Dropping \(s\) preserves the residue, and these five terms sum to
less than
\[
 (1+2^3+2\cdot4^3+8^3)D^3<T^3/256 .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\,\textup{(i)}]
Lemma~\ref{max:failure} excludes \(N\). Lemma~\ref{max:seam} covers
the integers from \(N+1\) up to the start of the upper part of
\(I(4096)\) and supplies \(\mathrm H(4096)\).
Lemmas~\ref{max:finite} and~\ref{max:large} supply both residue
assertions at every larger dyadic scale. Lemma~\ref{max:bands} and
the common endpoints of successive bands now cover all remaining
integers.
\end{proof}

%% file: count.tex
\section{Counting below \texorpdfstring{$2^{33}$}{2 to the power 33}}\label{cnt:lower}

For integers $0\le a\le b$ put
\[
   E(a,b)=\#\{n\in[a,b):n\notin S_7\}.
\]
We shall prove that $E(0,2^{33})=30\,426\,391$. The main work lies
between $3U(T)$ and the first few multiples of $P(2T)$ available at
the next scale, for $T=256,512,1024$. In this range, knowing which
residues occur among sums of four shorter cubes is insufficient.
We also need to know how high the sums in each residue class reach.

\subsection{Counting an interval}

We identify a finite set of non-negative integers with its bitset as
in Section~\ref{sec:bits}. On $[a,a+\ell)$ we seek a set $X$ with
\[
        i\in X\quad\Longleftrightarrow\quad a+i\in S_7
        \qquad(0\le i<\ell).
\]
Then $E(a,a+\ell)=\ell-\#(X\cap[0,\ell))$, since $i\mapsto a+i$
is a bijection onto the interval. We take unions before counting,
so multiple representations of the same integer cause no ambiguity.

Here is an exact way of counting the set bits in all the finite
checks below. Mask the integer encoding $X$ to its low $\ell$ bits
and pad with zeros to a length $D=32\lceil\ell/32\rceil$. Starting
with the resulting integer $z$, for $w=1,2,4,8,16$ in turn put
\[
 M_w=\frac{2^D-1}{2^w+1},\qquad
 z\gets (z\mathbin{\&} M_w)+
      \bigl(\lfloor z/2^w\rfloor\mathbin{\&} M_w\bigr),
\]
where $\&$ denotes bitwise conjunction. The mask selects the low
$w$ bits of each successive group of $2w$ bits. Each new group
therefore holds the sum of its two old fields, since
$2(2^w-1)<2^{2w}$ precludes a carry to the next group. Inductively
the sum of the final base-$2^{32}$ digits is the desired count.
Every place value is $1$ modulo $2^{32}-1$, so the least non-negative
remainder of $z$ modulo $2^{32}-1$ gives this count exactly whenever
$\ell<2^{32}-1$. Every individual bit count here satisfies this
inequality.

\subsection{The initial interval and four stretches with no exceptions}

The smallest cube of block length eight is $128P(256)=8\,421\,504$.
Below $8\,599\,027$ there is room for at most one such cube, with
coefficient $128$, $129$ or $130$, and none of greater length.
Consequently the appropriate set for the initial interval is
\[
 X=B_{7,7}\ \cup\
   \bigcup_{a=128}^{131}\bigl(aP(256)+B_{7,6}\bigr).
\]
The superfluous coefficient $131$ permits two doubling steps and
contributes no bit in the interval. We obtain
\[
 \#(X\cap[0,8\,599\,027))=7\,856\,179,\qquad
 E(0,8\,599\,027)=742\,848 .
\]
As a smaller check, $E(0,1\,076\,426)=172\,340$ using $B_{7,7}$ alone.

Write $T=2^m$, $p=P(T)$ and $U=U(T)$ locally. Suppose that for
each $i\in[s,s+p)$ there is a $b\in S_6$ with $b\le i$ and
$b\equiv i\pmod p$. Then
\begin{equation}\label{cnt:seed}
                 [(T/2)p+s,T^3)\subseteq S_7 .
\end{equation}
Indeed, take $i=s+((n-(T/2)p-s)\bmod p)$ for $n$ in this interval.
Then $n-b$ is a multiple of $p$ between $(T/2)p$ and $U=(T-1)p$,
so is itself a cube.

The following table gives $s$ and an endpoint $A_T\ge (T/2)p+s$
from which we use \eqref{cnt:seed}. In the first three rows the check
is that all bits of $[s,s+p)$ occur in
$\bigcup_{0\le a<2^k}(ap+B_{7,6})$. In the last row the same
interval occurs in $\mathcal C(256)+B_{7,5}$, so that $b=i$ works.
Each check amounts to shifting the indicated bitset right by $s$
and comparing its low $p$ bits with $2^p-1$.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$T$ & $p$ & $s$ & $k$ & $A_T$\\
\midrule
256  & $65\,793$     & $177\,523$     & 2 & $8\,599\,027$\\
512  & $262\,657$    & $1\,208\,336$  & 3 & $68\,553\,477$\\
1024 & $1\,049\,601$ & $1\,215\,085$  & 1 & $541\,594\,116$\\
2048 & $4\,196\,353$ & $9\,621\,054$  & -- & $4\,313\,850\,884$\\
\bottomrule
\end{tabular}
\end{center}

For $T=256,512,1024$ the cyclic calculation of Section~\ref{sec:bits}
also gives, in each case,
\begin{equation}\label{cnt:cover}
  \rho_p\bigl(\mathcal C(T/4)+B_{m-1,3}\bigr)=[0,p).
\end{equation}
Thus given $T^3\le n<3U$ we can take a sum $b$ of at most four
shorter cubes congruent to $n$ modulo $p$, with
\[
    b\le U(T/4)+3U(T/2)\le T^3-(T/2)p .
\]
This is the reason for prescribing one scale in \eqref{cnt:cover}.
Now $(n-b)/p$ lies between $T/2$ and $3(T-1)$, so
Lemma~\ref{lem:blocks} supplies at most three more cubes. This proves
$E(A_T,3U)=0$ for these three scales. At $T=2048$,
\eqref{cnt:seed} already reaches $2^{33}$.

\subsection{An exact test across a change of scale}

In the rest of this section let $T\in\{256,512,1024\}$, retaining
$m,p,U$ as above, and write $g=P(2T)$, $V=U(T/2)$. Direct
substitution gives
\[
       4U<Tg<A_{2T}\le (T+5)g<5U .
\]

\begin{lemma}\label{cnt:split}
Let $n=3U+x$ with $0\le x<A_{2T}-3U$. Then $n\in S_7$ if and
only if at least one row of the following table admits a $b$
satisfying both conditions.
\[
\begin{array}{ccl}
 b\text{ belongs to} & \text{congruence} & \text{size condition}\\
 \hline
 B_{m-1,4} & b\equiv x\pmod p & x\le b\\
 B_{m-1,3} & b\equiv x\pmod p & x\le U+b\\
 B_{m-1,2} & b\equiv x\pmod p & \text{none}\\
 S_6       & b\equiv n\pmod g & Tg+b\le n
\end{array}
\]
\end{lemma}

\begin{proof}
No scale larger than $2T$ can occur since $2TP(4T)>5U$.
Removing a cube at scale $2T$ gives the last row. Conversely the
last row makes $(n-b)/g$ an integer between $T$ and $T+4$,
an admissible coefficient.

Otherwise let $j$ be the number of cubes at scale $T$ and $b$ the
sum of the rest. Since $2U+7V<3U$, we have $j\ge3$. Also
$b\equiv n\equiv x\pmod p$ and $n-b\le jU$. The cases $j=3$,
$j=4$ and $j\ge5$ give the first, second and third rows respectively.

In the converse direction take $j=3,4,5$ in the respective rows.
Then $n-b$ is divisible by $p$, and $n-b\le jU$ by the size
condition in the first two cases and $n<5U$ in the third. In each
case
\[
     n-b\ge 3U-(7-j)V\ge j(T/2)p ,
\]
by direct substitution at the three scales. Lemma~\ref{lem:blocks} now gives exactly $j$ cubes for $n-b$.
\end{proof}

\subsection{Counting whole periods}

For $0\le x<U$ no cube at scale $2T$ fits and the second row of
Lemma~\ref{cnt:split} includes the third. Hence
\begin{equation}\label{cnt:interior}
\begin{split}
 3U+x\in S_7\quad\Longleftrightarrow\quad&
   x\bmod p\in\rho_p(B_{m-1,3})\\
 &{}\text{or }\ \exists b\in B_{m-1,4}:
             \ b\ge x,\quad b\equiv x\pmod p .
\end{split}
\end{equation}
For each residue the test remains true as $x$ decreases by
multiples of $p$ while staying non-negative. Beyond $4V$, the
maximum of $B_{m-1,4}$, only the first alternative survives.

Here are precise instructions for computing the intermediate counts.
For a finite set $Y$ of non-negative integers define
\[
 D_{h,k}(Y)=
 \{y-ah:y\in Y,\ 0\le a<2^k,\ ah\le y\}.
\]
Starting with $Y$, take its union with a copy shifted right by
$2^e h$ at steps $e=0,\ldots,k-1$. Induction on $k$ gives the
formula, since shifts to the right discard only negative positions.
If $Y\subseteq[0,2048p)$, this gives
\begin{equation}\label{cnt:down}
 z\in D_{p,11}(Y)\quad\Longleftrightarrow\quad
 \exists y\in Y:\ y\ge z,\quad y\equiv z\pmod p
 \qquad(z\ge0).
\end{equation}

For an interval $[L,H)=[ip,jp)$ with
$4U(T/4)<L<H\le U$, compute the set of offsets $z=x-L$ as follows.
Collect the $c$ terms of scale $T/2$ in a sum of at most four
shorter cubes. We may omit $c=0$ since then the sum is less than $L$.
Write $s=P(T/2)$ and $Y_c=B_{m-2,4-c}$. By Lemma~\ref{lem:blocks}
the remaining possibilities are exactly
\[
 b=as+y,\qquad y\in Y_c,\qquad cT/4\le a\le c(T/2-1),
 \qquad 1\le c\le4 .
\]
Start with $R=\rho_p(B_{m-1,3})$ and $Z=\varnothing$. For each
$c$ split its coefficient interval at $f=\lfloor H/s\rfloor$.
\begin{enumerate}
\item For $a>f$ add $\rho_p(as+Y_c)$ to $R$ by union.
Here $as>H$, so the size condition holds throughout the window.
Compute these sets by rotating $\rho_p(Y_c)$ through $as$ positions.
\item For $a\le f$ add to $Z$ the non-negative positions $as+y-L$
with $y\in Y_c$. Keep positions at or beyond $H-L$ at this stage,
since they can still certify smaller offsets.
\end{enumerate}
Both operations admit a short implementation. For a nonempty
coefficient interval $[u,v]$ of either type let
$k=\lfloor\log_2(v-u+1)\rfloor$. The first and last $2^k$
coefficients cover the interval, with harmless overlap.
For rotations use cyclic doubling from each of the two initial
coefficients. For the second operation, take each of the two final
coefficients $a_0=v,u+2^k-1$ in turn. Shift $Y_c$ by $a_0s-L$,
using a right shift when negative, and apply $D_{s,k}$. This works
because the other coefficients in the group are obtained by
subtracting $0,\ldots,2^k-1$ from $a_0$. A whole interval may be
skipped when $vs+(4-c)U(T/4)<L$.

Since $4V<2048p$, equation~\eqref{cnt:down} applies to $Z$.
Since $p\mid L$, the required bitset on $[0,H-L)$ is exactly
\begin{equation}\label{cnt:window}
 D_{p,11}(Z)\ \cup\ \bigcup_{0\le a<2^d}(ap+R),
 \qquad d=\lceil\log_2(j-i)\rceil .
\end{equation}
Indeed, membership in the first set means $z$ can be reached by
subtracting multiples of $p$ from some $b-L$ in the second operation.
The repeated copies of $R$ give the remaining alternatives of
\eqref{cnt:interior}. Thus the number of exceptions in this window is the number of
zero bits at positions $0,\ldots,H-L-1$.

We index periods from zero, so period $i$ means
$ip\le x<(i+1)p$. For the values of $I$ below,
\eqref{cnt:window} gives no missing bit in period $I-1$.
Monotonicity in each residue now covers all periods $0,\ldots,I-1$.
The intervening windows from $I$ to $J=T/2$ give the following
counts. All endpoints in the table are period indices.
\begin{center}
\begin{tabular}{rrr@{\qquad}rrr}
\toprule
$T$ & $[i,j)$ & Exceptions & $T$ & $[i,j)$ & Exceptions\\
\midrule
256  & $[31,128)$  & $1\,047\,605$ & 1024 & $[292,324)$ & $681\,453$\\
512  & $[74,202)$  & $1\,270\,791$ & 1024 & $[324,356)$ & $754\,250$\\
512  & $[202,256)$ & $849\,916$    & 1024 & $[356,388)$ & $837\,485$\\
1024 & $[164,196)$ & $7\,230$      & 1024 & $[388,420)$ & $869\,984$\\
1024 & $[196,228)$ & $61\,984$     & 1024 & $[420,452)$ & $869\,984$\\
1024 & $[228,260)$ & $261\,245$    & 1024 & $[452,484)$ & $869\,984$\\
1024 & $[260,292)$ & $636\,098$    & 1024 & $[484,512)$ & $761\,236$\\
\bottomrule
\end{tabular}
\end{center}
Since $Jp>4V$, each period in $Jp\le x<U$ has
$e=p-\#\rho_p(B_{m-1,3})$ exceptions. As $U=(T-1)p$,
the number of such periods is $T-1-J$. Adding their contribution
to the intervening counts gives
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$T$ & $I$ & $J$ & $e$ & $(T-1-J)e$ & $E(3U,4U)$\\
\midrule
256  & 31  & 128 & $14\,284$ & $1\,814\,068$ & $2\,861\,673$\\
512  & 74  & 256 & $15\,748$ & $4\,015\,740$ & $6\,136\,447$\\
1024 & 164 & 512 & $27\,187$ & $13\,892\,557$ & $20\,503\,490$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The first cubes at the next scale}

It remains to count on $[4U,A_{2T})$. Put $\ell=A_{2T}-4U$ and
$\delta=Tg-4U$. Write $n=4U+z$, where $0\le z<\ell$.
The first row of Lemma~\ref{cnt:split} is impossible since $4V<U$.
The next two rows ask respectively for a sum in $B_{m-1,3}$
congruent to $z$ and at least $z$, or for any sum in $B_{m-1,2}$
congruent to $z$, both modulo $p$. For a residue set $R$ put
$F(R)=\bigcup_{a=0}^{31}(ap+R)$. Since $\ell\le32p$,
these rows give exactly the union of
\[
 D_{p,11}(B_{m-1,3})\qquad\text{and}\qquad
 F\bigl(\rho_p(B_{m-1,2})\bigr)
\]
on this interval of offsets. For $T=512,1024$ we can reduce the
size of the first calculation. We have $\ell\le(T/4)P(T/2)$, so
a triple containing a cube at scale $T/2$ automatically meets the
size bound. Thus the first set may be replaced on $[0,\ell)$ by
\[
 D_{p,11}(B_{m-2,3})\ \cup\
 F\bigl(\rho_p(\mathcal C(T/2)+B_{m-1,2})\bigr).
\]

For the last row of Lemma~\ref{cnt:split} we have
$n-Tg<\ell-\delta\le 16\,843\,008=2\cdot8\,421\,504$
and $n-Tg<8g$. Below this first bound the sums in $S_6$ are
exactly those in
\[
       Y=B_{7,6}\ \cup\ \bigl(\mathcal C(256)+B_{7,5}\bigr),
\]
since at most one term of length eight and no longer term can occur.
Writing the coefficient at scale $2T$ as $T+a$, we see that the
last row contributes the offsets in $\bigcup_{a=0}^{7}(\delta+ag+Y)$. Taking the union of all three contributions, then
counting the zero bits below $\ell$, gives
\begin{center}
\begin{tabular}{rrrr}
\toprule
$T$ & $\delta$ & $\ell$ & $E(4U,A_{2T})$\\
\midrule
256 & $131\,332$ & $1\,444\,617$ & $48\,348$\\
512 & $524\,804$ & $4\,723\,208$ & $61\,239$\\
1024 & $2\,098\,180$ & $18\,883\,592$ & $72\,346$\\
\bottomrule
\end{tabular}
\end{center}

For each $T$ we have partitioned $[A_T,A_{2T})$ at $3U(T)$ and
$4U(T)$. The three intervals $[A_T,A_{2T})$ are consecutive, and
$[A_{2048},2^{33})$ is full. Including the initial interval yields
\begin{equation}\label{cnt:subtotal}
\begin{split}
 E(0,2^{33})={}&742\,848+(2\,861\,673+48\,348)\\
              &{}+(6\,136\,447+61\,239)+(20\,503\,490+72\,346)\\
             ={}&30\,426\,391 .
\end{split}
\end{equation}

\section{The thirteen remaining residue classes}\label{cnt:upper}

We now count on $[2^{33},N+1)$, where $N=34\,376\,221\,854$.
Throughout this section put $p=P(2048)=4\,196\,353$,
$h=P(1024)=1\,049\,601$ and $k=P(512)=262\,657$.
Write $n=qp+r$ with $0\le r<p$, and call a cube \emph{short}
if its block length is at most ten. The endpoints satisfy
\[
          2^{33}=2047p+1,\qquad N=8191p+3\,894\,431 .
\]
For most residues, a sum of three or fewer short cubes leaves a
multiple of $p$ attainable with at most four cubes of block length eleven.
For the remaining residues we shall determine exactly how far
at most three cubes of length eleven can take us. Strach's
\texttt{count/outputs/cand.txt}~\cite{StrachCode} records the thirteen
missing residues as a count. The split into $19\,897$ and six below
and above the first cube of length twelve is also in~\cite[\S3]{Strach}.

\subsection{Residue checks}

Let $R$ consist of the entries in the first column of
Table~\ref{cnt:rows}. The next four columns certify the largest
short sum in that residue using at most four cubes. The final
column lists the exceptional quotients among $8190$ and $8191$.

\begin{table}[htbp]
\centering
\caption{The thirteen residues and their four-term witnesses.
A dash indicates that both final quotients give representations.}
\label{cnt:rows}
\begin{tabular}{rrrrrr}
\toprule
$r$ & $t$ & $d$ & $i$ & $j$ & Exceptional final $q$\\
\midrule
$134\,671$     & 518 & 1979 & 361 & 113 & --\\
$396\,301$     & 518 & 1980 & 358 & 113 & --\\
$1\,011\,363$  & 520 & 1985 & 372 & 118 & 8190\\
$1\,184\,272$  & 518 & 1980 & 361 & 113 & --\\
$1\,441\,800$  & 516 & 1973 & 358 & 113 & --\\
$1\,447\,953$  & 519 & 1985 & 358 & 113 & --\\
$2\,229\,771$  & 516 & 1973 & 361 & 113 & --\\
$2\,235\,924$  & 519 & 1985 & 361 & 113 & 8191\\
$2\,487\,299$  & 514 & 1966 & 358 & 113 & 8191\\
$3\,275\,270$  & 514 & 1966 & 361 & 113 & --\\
$3\,543\,053$  & 517 & 1979 & 358 & 113 & 8191\\
$3\,631\,774$  & 519 & 1985 & 366 & 118 & 8191\\
$3\,894\,431$  & 519 & 1985 & 367 & 118 & 8191\\
\bottomrule
\end{tabular}
\end{table}

For clarity we give the full set of cyclic tests needed here. Put
$C=\mathcal C(1024)$ and $C'=\mathcal C(512)$.
Using the residue recurrence of Section~\ref{sec:bits}, we obtain
\begin{align}
 R\cup \rho_p\bigl((C\cup C')+B_{10,2}\bigr)
         &=[0,p),\label{cnt:triplecover}\\
 R\cap\bigl(\rho_p(B_{10,3})\cup
       \rho_p(3C+B_{10,1})\bigr)&=\varnothing,\label{cnt:exclude}\\
 (r-dh)\bmod p&\notin\rho_p(B_{8,2})
       \quad(r\in R,\ 2016\le d\le2046).\label{cnt:tiny}
\end{align}
In \eqref{cnt:triplecover} add each of the two scales separately
to the residue set of $B_{10,2}$ and take the union with the
thirteen marked positions. In \eqref{cnt:exclude} the second
residue set is obtained by adding $C$ three times to
the residue set of $B_{10,1}$. The last test reads $13\cdot31$
positions of a single bitset.

Together \eqref{cnt:triplecover} and \eqref{cnt:exclude} show that
$R$ is exactly the complement of $\rho_p(B_{10,3})$. Moreover,
when $r\notin R$ the former supplies $b\in B_{10,3}$ with
$b\equiv r\pmod p$ and
\[
       256k\le b\le 3U(1024).
\]
The bounds on $n$ now give $1024\le(n-b)/p\le8188=4\cdot2047$.
Lemma~\ref{lem:blocks} supplies at most four cubes of length eleven,
and hence $n\in S_7$.

\subsection{Maximising the sum of four short cubes}

\begin{lemma}\label{cnt:maximum}
For each row of Table~\ref{cnt:rows},
\[
    \max\{b\in B_{10,4}:b\equiv r\pmod p\}=tp+r .
\]
\end{lemma}

\begin{proof}
In each row direct multiplication gives
\[
      dh+ik+jP(128)=tp+r,\qquad P(128)=16\,513 .
\]
The bounds $1024\le d\le2046$, $256\le i\le511$ and
$64\le j\le127$ show that two cubes at scale $1024$, one at
$512$ and one at $128$ attain the proposed maximum.

For the upper bound fix a row and consider a sum in the given
residue. Three or more terms from $C$ are impossible by
\eqref{cnt:exclude}. At most one gives a sum at most
$U(1024)+3U(512)<514p$, whereas $t\ge514$. Thus only sums with
exactly two terms from $C$ need further consideration. Denote their
combined coefficient by $a$, so $1024\le a\le2046$.

If the remaining terms belong to scales at most $256$, then for
$a\le2015$ the sum is at most $2015h+2U(256)<514p$.
Larger $a$ are excluded by \eqref{cnt:tiny}. Otherwise write
the sum as
\[
      ah+vk+b,\qquad 256\le v\le511,\qquad b\in B_{9,1}.
\]
Here $b$ may be zero or any single cube of scale at most $512$.
For $a<1800$
the sum is at most $1799h+2U(512)<514p$, so assume
$1800\le a\le2046$.

We can recover $a$ and $v$ from $b$ and $r$. Indeed,
$16h=4p+8204$ and $16k=p+6159$. Put
\[
    u=\bigl(16(r-b)-3\,754\,845\bigr)\bmod p,
\]
where $3\,754\,845$ is the remainder of
$1800\cdot8204+256\cdot6159$ modulo $p$.
Writing $x=a-1800$ and $y=v-256$, we obtain the integer equality
\[
      u=8204x+6159y ,
\]
since $0\le8204x+6159y\le8204\cdot246+6159\cdot255
=3\,588\,729<p$. As $1283\cdot8204=1+1709\cdot6159$,
we must have
\[
        x=(1283u)\bmod6159,\qquad y=(u-8204x)/6159 .
\]
Here the first remainder recovers $x$ uniquely because $x\le246$.

This leaves $512$ checks per row. Run through
$b=0$ and $b=cP(2^l)$ for $1\le l\le9$ and
$2^{l-1}\le c<2^l$. Compute $u,x,y$ as above, discarding any
case where $x>246$ or $y$ is not an integer in $[0,255]$. Form
$z=(1800+x)h+(256+y)k+b$ and retain it if $z\bmod p=r$.
The counts of retained candidates in table order are
\[
               7,\ 7,\ 3,\ 7,\ 7,\ 7,\ 7,\ 7,\ 7,\ 7,\ 7,\ 3,\ 3 .
\]
In every row the largest retained $\lfloor z/p\rfloor$ is the
displayed $t$. The recovery identities show that every possible
improvement would be retained. This proves the upper bound.
\end{proof}

\subsection{The quotient cut-off and the last two tests}

For $r\in R$ and $n$ in the interval under consideration, we claim
that
\begin{equation}\label{cnt:cutoff}
             n\in B_{11,7}\quad\Longleftrightarrow\quad
             q\le6141+t .
\end{equation}
Indeed, when $q\le6141+t$ the four-term witness leaves
$(q-t)p$, where $q-t\ge2047-520\ge1024$ and
$q-t\le6141=3\cdot2047$. By Lemma~\ref{lem:blocks} at most
three additional terms suffice.

Conversely, in a representation from $B_{11,7}$ let $a$ count
the terms of length eleven. If $a\ge4$, removing them leaves
at most three short terms in residue $r$, contrary to
\eqref{cnt:exclude}. If $a\le2$, then
$n\le 2U(2048)+5U(1024)<6141p$. For $a=3$ the combined coefficient
is at most $6141$ and the short part is at most $tp+r$ by
Lemma~\ref{cnt:maximum}. This proves \eqref{cnt:cutoff}.

The only longer cube small enough is
\[
         W=2048P(4096)=34\,368\,129\,024
           =8189p+4\,194\,307.
\]
Indeed $N-W=8\,092\,830<P(4096)$, and all greater scales start
above $N$. Even a cube of block length eight exceeds $N-W$.
Thus for $r\in R$ we have the full test
\[
 n\notin S_7\quad\Longleftrightarrow\quad
 q\ge6142+t\quad\text{and}\quad
 \bigl(n<W\ \text{or}\ n-W\notin B_{7,6}\bigr).
\]
In particular every $q$ from $6142+t$ through $8189$ gives an
exception, since $r\le3\,894\,431<4\,194\,307$. Both $8190p+r$
and $8191p+r$ lie in $[W,N]$ for every listed residue. Reading
bits $qp+r-W$ of $B_{7,6}$ for these two quotients gives the
last column of Table~\ref{cnt:rows}, with six zero bits in all.

\begin{proof}[Proof of Theorem~\ref{thm:main}(ii)]
Distinct residues give disjoint sets of integers, and within one
residue the quotient determines the integer uniquely. The
consecutive quotients ending at $8189$ contribute $2048-t$
exceptions per row, disjoint from the two final tests. Hence
\[
 E(2^{33},N+1)=\sum_{r\in R}(2048-t_r)+6
               =19\,897+6=19\,903 ,
\]
where $t_r$ denotes the second entry of the row for $r$. Adding
\eqref{cnt:subtotal} gives $30\,426\,391+19\,903=30\,446\,294$.
The empty sum accounts for zero, and part~(i) of the theorem
excludes further exceptions above $N$. The two disjoint ranges
therefore account for all positive exceptions.
\end{proof}

%% file: verification.tex
\section{Formal verification and reproducibility}\label{sec:lean}

The accompanying project uses Lean 4.36.0 and its standard library.
Its two main results are \texttt{seven\_greatest\_exception} and
\texttt{seven\_exception\_count}. The former asserts precisely part~(i)
over the natural numbers. For part~(ii) the statement is
\[
 \exists\, E:\mathrm{List}\ \mathbb N,\quad
 \mathrm{Nodup}(E)\ \land\ |E|=30\,446\,294\ \land\
 \forall n\in\mathbb N,\quad
 \bigl(n\in E\ \longleftrightarrow\ 0<n\ \land\ n\notin S_7\bigr).
\]
Here \(\mathrm{Nodup}\) excludes duplicate exceptions. It imposes no
restriction on summands. The predicate \texttt{Cubes.Sums} starts with
\(n=0\) for zero slots. A further slot either leaves the sum unchanged or
adds a positive cube. This is exactly the convention of the introduction.

\paragraph{Correspondence with the proof.}
The common definitions and bounded bitset lemmas are from the binary
cubes development~\cite{Base}. The implication from a bit to a sum is
unconditional. Its converse uses the next-length bound in
Section~\ref{sec:bits} or an explicit bound on the summands.
The cyclic version in \texttt{Tail.Residue} represents residues of
bounded sums in both directions. In the namespace \texttt{Cubes.Seven},
\texttt{lastFails} proves the obstruction,
\texttt{seam} and \texttt{highFirst} handle the first scale,
\texttt{highSmall} and \texttt{lowSmall} handle the matrices, and
\texttt{highLarge} and \texttt{lowLarge} prove the uniform assertions.
The theorem \texttt{tail} combines their ranges. For the four offsets in
\eqref{max:gaps} the Lean proof checks the entire union of the two bitsets
directly. The four displayed decompositions give a way to check the
same step by hand once the gaps have been found.

In the namespace \texttt{SevenCount}, \texttt{Card} uses a duplicate-free
list with the half-open bounds included in the membership condition.
\texttt{pop\_eq} and \texttt{card\_bits} turn a verified bit test into a
list length. The equivalences \texttt{split} and \texttt{Light.chart\_iff}
justify the local computations. The lemma \texttt{join} concatenates
witness lists on adjacent intervals, whose common endpoint belongs only to
the right interval. The results \texttt{lower} and \texttt{Upper.upper}
give the two subtotals. The equivalence \texttt{exact\_iff} uses part~(i)
and the empty sum to pass from \([0,N+1)\) to all positive integers.
The length is independent of the order of enumeration by
\texttt{seven\_exception\_count\_unique}.

For reference, the following table gives the partition in ordinary
decimal coordinates. The last column identifies the declarations in
\texttt{SevenCount} used to assemble the count. The three
nonzero interior counts are grouped as in Section~\ref{cnt:lower}.
\begin{center}
\small
\begin{tabular}{rrrl}
\toprule
Lower bound & Exclusive upper bound & Exceptions & Declaration\\
\midrule
$0$ & $8\,599\,027$ & $742\,848$ & \texttt{prefix}\\
$8\,599\,027$ & $50\,331\,645$ & $0$ & \texttt{mid256}\\
$50\,331\,645$ & $67\,108\,860$ & $2\,861\,673$ & \texttt{lowerPre}\\
$67\,108\,860$ & $68\,553\,477$ & $48\,348$ & \texttt{edge256}\\
$68\,553\,477$ & $402\,653\,181$ & $0$ & \texttt{mid512}\\
$402\,653\,181$ & $536\,870\,908$ & $6\,136\,447$ & \texttt{lowerA}\\
$536\,870\,908$ & $541\,594\,116$ & $61\,239$ & \texttt{edge512}\\
$541\,594\,116$ & $3\,221\,225\,469$ & $0$ & \texttt{mid1024}\\
$3\,221\,225\,469$ & $4\,294\,967\,292$ & $20\,503\,490$ & \texttt{lowerB}\\
$4\,294\,967\,292$ & $4\,313\,850\,884$ & $72\,346$ & \texttt{edge1024}\\
$4\,313\,850\,884$ & $8\,589\,934\,592$ & $0$ & \texttt{mid2048}\\
$8\,589\,934\,592$ & $34\,376\,221\,855$ & $19\,903$ & \texttt{Upper.upper}\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Reproduction.}
From the project root, run \texttt{lake build Solution} with the pinned
toolchain. The proofs use kernel reduction for the finite decisions,
including the numerical certificates. Intermediate checksums and
diagnostic counts in the exposition need not be supplied to the proof.
The two statements can be compared with the isolated
\texttt{Challenge} module using \texttt{lake comparator}. The project
README gives the stack and sandbox requirements.
Only the statement module contains the two deliberate Comparator holes.
The proof modules are independent of it. Both theorems use only the
standard axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. The proofs require neither Mathlib nor external
computation files.

\paragraph{Attribution and use of AI.}
Strach reports~\cite[\S\S3--4 and contributions]{Strach} that Claude wrote
the first program and the interval proof \texttt{Seven.seven\_range}, Claude Opus 5.5 developed the lattice
argument and its Lean proof, and Codex (GPT-6.3 Astra) wrote the second
program and designed the chain of intervals. Mistral suggested proving
that all residue classes are reached at every length. Claude Opus 5.6 repeated checks and wrote the
preprint. Strach directed that work.

This work is part of BarisLabs, an independent research initiative led by Baris Ari exploring methodologies of utilizing AI in scientific discovery and formal verification. The research brings together multiple AI models, including astra 6.3, sol 6.2, opus 5.6 and qwen4, using tools such as Codex and Claude Code. For most of this paper, Codex agents using astra 6.3
developed the arguments and computational checks, wrote the Lean proofs and
drafted the manuscript. Separate agents reviewed the mathematics and code.
Lean verified the proofs. Lean Doctor grouped diagnostics from two build
logs, including negative controls. No human peer review is claimed.